\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\eu}{\phi_{\mathrm E}}

\newcommand{\pluslog}{\log^{+}}
\newcommand{\Eb}{\bar E}
\newcommand{\ve}{\varepsilon}

\begin{document}

\hypersetup{pdftitle={Two Lambert series of the wrong parity at Pisot and Salem bases},pdfauthor={Shawn Krisman}}
\title[Wrong-parity Lambert series at Pisot and Salem bases]{Two Lambert series of the wrong parity lie outside
$\QQ(b)$ for every Pisot or Salem number $b$}

\author{Shawn Krisman}


\begin{abstract}
Let $b>1$ be a real algebraic integer whose other conjugates all lie in the closed unit disk. We prove that the
Lambert series $\sum_{k\ge1}\chi_{-3}(k)\,k/(b^k-1)$ and $\sum_{k\ge1}\chi_{-4}(k)\,k/(b^k-1)$, where $\chi_{-3}$ and
$\chi_{-4}$ are the nontrivial characters modulo $3$ and $4$, do not lie in $\QQ(b)$. For integers $b\ge2$ this is
the irrationality theorem of \cite{KriQL}. Consequences: for every integer $T\ge3$, if $U_m$ and $V_m$ are the
Lucas sequences of $x^2-Tx+1$, then $\sum_{m\ge1}U_m/V_m^2$ and $\sum_{m\ge1}U_m/(V_m+1)^2$ lie outside
$\QQ(\sqrt{T^2-4})$; in particular $\sum_{m\ge1}F_{2m}/L_{2m}^2\notin\QQ(\sqrt5)$ and
$\sum_{m\ge1}P_{2m}/Q_{2m}^2\notin\QQ(\sqrt2)$ for the Fibonacci, Lucas, Pell and Pell--Lucas numbers. The proof
combines the determinants and the arithmetic estimates of \cite{KriQL} with the polynomial normalisation and the disk
bound of twinheterodox for algebraic bases \cite{TH623,TH644}.
\end{abstract}

\maketitle
\enlargethispage{4pt}

\section{Introduction}

Let $\chi_{-3}$ and $\chi_{-4}$ be the nontrivial Dirichlet characters modulo $3$ and $4$. For a real number $b>1$ put
\[
D_{-3}(b)=\sum_{k\ge1}\chi_{-3}(k)\,\frac{k}{b^k-1},\qquad D_{-4}(b)=\sum_{k\ge1}\chi_{-4}(k)\,\frac{k}{b^k-1}.
\]

\begin{theorem}\label{thm:main}
Let $b>1$ be a real algebraic integer such that every conjugate of $b$ other than $b$ has modulus at most $1$. Then
\[
D_{-3}(b)\notin\QQ(b)\qquad\text{and}\qquad D_{-4}(b)\notin\QQ(b).
\]
\end{theorem}

The bases in Theorem~\ref{thm:main} are the integers $b\ge2$, the Pisot numbers and the Salem numbers. For integers
$b\ge2$ the statement is \cite[Theorems~1.1 and~1.2]{KriQL}. With $q=1/b$, $D_\chi(b)=\sum_k\chi(k)\,k\,q^k/(1-q^k)$ is
a twist of the $q$-zeta value $\zeta_q(2)$ in which the character sits on the weighted divisor: its $q$-expansion
coefficients are $\sum_{k\mid N}\chi(k)k$, an Eisenstein-type series of weight $2$ with an odd character, outside the
classical family (see \cite[\S1]{KriQL}). Expanding $1/(b^k-1)$ and multiplying by $b^{2m}/b^{2m}$
\cite[\S1]{KriQL},
\begin{equation}\label{eq:mform}
D_{-3}(b)=\sum_{m\ge1}\frac{b^m-b^{-m}}{(b^m+1+b^{-m})^2},\qquad
D_{-4}(b)=\sum_{m\ge1}\frac{b^m-b^{-m}}{(b^m+b^{-m})^2}.
\end{equation}

For an integer $T\ge3$ let $U_m=U_m(T)$ and $V_m=V_m(T)$ be the Lucas sequences of $x^2-Tx+1$:
$U_0=0$, $U_1=1$, $V_0=2$, $V_1=T$, and $W_{m+1}=TW_m-W_{m-1}$ for $W\in\{U,V\}$. If
$\beta=(T+\sqrt{T^2-4})/2$, then $\beta^m-\beta^{-m}=\sqrt{T^2-4}\,U_m$ and $\beta^m+\beta^{-m}=V_m$, so
\eqref{eq:mform} gives
\begin{equation}\label{eq:UV}
D_{-4}(\beta)=\sqrt{T^2-4}\,\sum_{m\ge1}\frac{U_m}{V_m^2},\qquad
D_{-3}(\beta)=\sqrt{T^2-4}\,\sum_{m\ge1}\frac{U_m}{(V_m+1)^2}.
\end{equation}

\begin{corollary}\label{cor:lucas}
\textup{(i)} For every integer $T\ge3$,
\[
\sum_{m\ge1}\frac{U_m(T)}{V_m(T)^2}\notin\QQ\bigl(\sqrt{T^2-4}\bigr)\qquad\text{and}\qquad
\sum_{m\ge1}\frac{U_m(T)}{(V_m(T)+1)^2}\notin\QQ\bigl(\sqrt{T^2-4}\bigr).
\]
\textup{(ii)} Let $F_n,L_n$ be the Fibonacci and Lucas numbers, and $P_n,Q_n$ the Pell and Pell--Lucas numbers
\textup{(}$P_0=0$, $P_1=1$, $Q_0=Q_1=2$, $W_{n+1}=2W_n+W_{n-1}$\textup{)}. Then
\begin{gather*}
\sum_{m\ge1}\frac{F_{2m}}{L_{2m}^2}\notin\QQ(\sqrt5),\qquad\sum_{m\ge1}\frac{F_{2m}}{(L_{2m}+1)^2}\notin\QQ(\sqrt5),\\
\sum_{m\ge1}\frac{P_{2m}}{Q_{2m}^2}\notin\QQ(\sqrt2),\qquad\sum_{m\ge1}\frac{P_{2m}}{(Q_{2m}+1)^2}\notin\QQ(\sqrt2).
\end{gather*}
\textup{(iii)} With $\phi=(1+\sqrt5)/2$,
\begin{align*}
D_{-4}(\phi)&=\sum_{m\ \mathrm{even}}\frac{\sqrt5\,F_m}{L_m^2}+\sum_{m\ \mathrm{odd}}\frac{L_m}{5F_m^2}\notin\QQ(\sqrt5),\\
D_{-3}(\phi)&=\sum_{m\ \mathrm{even}}\frac{\sqrt5\,F_m}{(L_m+1)^2}+\sum_{m\ \mathrm{odd}}\frac{L_m}{(\sqrt5\,F_m+1)^2}
\notin\QQ(\sqrt5).
\end{align*}
\end{corollary}

Numerically
\begin{gather*}
\sum_{m\ge1}\frac{F_{2m}}{L_{2m}^2}=0.2124161303920853559643\ldots,\\
\sum_{m\ge1}\frac{F_{2m}}{(L_{2m}+1)^2}=0.1464643989536474078370\ldots .
\end{gather*}
The identities \eqref{eq:UV} for $T=3,4,6,7$, the
Fibonacci and Pell forms in (ii) and the two series in (iii) were checked numerically to more than $55$ digits
(\texttt{identities\_check.py} in \texttt{anc/}).

\emph{Status of the inputs.} The argument below is complete given the results of \cite{KriQL} that we quote. That
paper is itself an unrefereed preprint, and so are the papers of twinheterodox from which we take the two new steps;
we reprove those two steps here in the form we need. From \cite{KriQL} we use the local bounds at roots of unity
(including case~B for $\chi_{-3}$, \cite[\S6.5]{KriQL}), the $b$-adic content, the size of the exponents, and the
proofs of the real decay and the nonvanishing, which we check for real $b>1$; we make no claim about them beyond what
\cite{KriQL} proves.

\subsection*{The method} Theorem~\ref{thm:main} is the integer-base proof of \cite{KriQL} plus two steps that
twinheterodox introduced in \cite[Lemma~2.1 and \S4]{TH623} and used again in \cite{TH639} and \cite[Lemmas~4
and~5]{TH644}; we used the same transfer for $\sum b^{3n}/(b^{2n}-1)^3$ in \cite{KriLP}:
\begin{enumerate}
\item the arithmetic saving of \cite{KriQL} at the $b$-adic places, valid at every prime base $b=p$, turns the
normalised determinant into a polynomial $P_K(x,X)\in\ZZ[x,X]$ in the base $x$ and the unknown $X$
(Lemma~\ref{lem:poly});
\item for fixed $X$ this polynomial is at most $\exp(O(K^2\log^3K))$ on the closed unit disk (Lemma~\ref{lem:disk}).
\end{enumerate}
The real place gives $|P_K(b,D_\chi(b))|\le b^{-(\delta_\chi+o(1))K^3}$ with the margins $\delta_{\chi_{-3}}=0.0190497\ldots$
and $\delta_{\chi_{-4}}=0.0032093\ldots$ of \cite{KriQL}, which do not depend on $b$; the other places cost
$o(K^3)$; and the norm of the algebraic integer $h^MP_K(b,D_\chi(b))$ gives the contradiction. What has to be checked is
that the inputs of \cite{KriQL} hold for every real $b>1$ (the real-place estimates there are written for $b\ge2$;
Proposition~\ref{prop:decay}), and the disk bound for the kernels of \cite{KriQL}.

\subsection*{Related results} twinheterodox has proved several statements of the form ``$\notin\QQ(b)$ at Pisot and
Salem bases'': $\sum n^2/(b^n-1)\notin\QQ(b)$ \cite{TH623}; $\sum n/(b^n+b^{-n})\notin\QQ(b)$, the $q$-Catalan value,
with $\sum n/L_{2n}\notin\QQ(\sqrt5)$ as a consequence \cite{TH639}; and the same for the conductor-$3$ series
$\sum m\,b^m/(b^{2m}+b^m+1)$ \cite{TH644}, whose integer-base irrationality is \cite{KriX3}. At real quadratic units
there are further results for $\chi_{-4}$ with Lucas-type denominators \cite{TH942}. In those of these results that
involve a character, it sits on the co-divisor, $\sum_{d\mid N}\chi(N/d)\,d$; in $D_\chi$ it sits on the weighted
divisor, and we are not aware of an earlier result for these numbers beyond the integer case \cite{KriQL}.

\section{\texorpdfstring{Setup and the inputs from \cite{KriQL}}{Setup and the inputs}}\label{sec:setup}

Let $\chi\in\{\chi_{-3},\chi_{-4}\}$, let $f\in\{3,4\}$ be its conductor and $\ve=e^{2\pi i/f}$. Put $\lambda=\frac78$ for
$\chi_{-3}$ and $\lambda=\frac45$ for $\chi_{-4}$, and $M=M_K=\lfloor\lambda K\rfloor$ for $K\ge2$. Let
$R(y)=\sum_{k\ge1}\chi(k)\,k\,y^k=y(1-y^2)/\Phi_f(y)^2$, with $\Phi_3=1+y+y^2$ and $\Phi_4=1+y^2$.

\subsection*{The formal determinant} We use the construction of \cite[\S2]{KriQL} in the formal parameter $\tau$. Put
$\nu_k=\chi(k)\,k\,\tau^k/(1-\tau^k)$ ($k\ge0$, so $\nu_0=0$), $S_a=\sum_{n=1}^aR(\tau^n)$ and
$D_M(s)=\prod_{a=1}^M(1-\tau^as)$. Let $L_X$ be the linear map on the span of the $s^k$ and the $(1-\tau^as)^{-1}$,
$1\le a\le M$, with $L_X(s^k)=\nu_k$ and $L_X((1-\tau^as)^{-1})=X-S_a$, and put
\[
\Delta_{K,\tau}(X)=\det\bigl[L_X(s^{i+j}/D_M)\bigr]_{0\le i,j<K}\in\QQ(\tau)[X].
\]
Its $X$-degree is at most $M$, and its coefficients have poles only at $\tau=0$ and at roots of unity \cite[\S2 and
Lemma~2.2]{KriQL}. We write $x=1/\tau$ for the base and $\Delta_K(x;X)=\Delta_{K,1/x}(X)\in\QQ(x)[X]$.

\subsection*{Values at a real base} Let $b>1$ be real and $q=1/b\in(0,1)$. For $h=\sum_kh_ks^k$ analytic on a
neighbourhood of $|s|\le q$ put $(\Theta h)(y)=\sum_{k\ge1}\chi(k)\,k\,h_ky^k$ and $L(h)=\sum_{m\ge1}(\Theta h)(q^m)$;
the sum converges absolutely. Then
\begin{equation}\label{eq:jets}
(\Theta h)(y)=\frac{(\theta h)(\ve y)-(\theta h)(\ve^{-1}y)}{\ve-\ve^{-1}},\qquad\theta=s\,\frac{d}{ds},
\end{equation}
so $L(h)$ depends only on the $1$-jets of $h$ at the nodes $\ve^{\pm1}q^m$, $m\ge1$, all in $|s|\le q$. Moreover
$L(s^k)=\nu_k(q)$ and $L(1/(1-q^as))=D_\chi(b)-S_a(q)$ \cite[(2.3) and Lemma~2.1]{KriQL}. These are stated there for
integers $b$, but their proofs (summing geometric series) use only $0<q<1$. Since $b$ is not a root of unity,
$\Delta_K(b;X)$ is defined, and
\[
\Delta_K\bigl(b;D_\chi(b)\bigr)=\det\bigl[L(s^{i+j}/D_M)\bigr]_{0\le i,j<K},\qquad D_M(s)=\prod_{a=1}^M(1-q^as).
\]

\subsection*{The exponents} Let $\Eb(d)=\Eb_{K,M}(d)\ge0$ be the exponents of \cite[Definition~6.2]{KriQL}; they
depend only on $\chi$, $K$, $M$ and $d$. Put
\[
C_K(x)=\prod_{d\ge1}\Phi_d(x)^{\Eb(d)}\in\ZZ[x],\qquad G=G(K)=(K-1)\frac{M(M+1)}2 .
\]
We use the following facts from \cite{KriQL}.
\begin{enumerate}
\item[(A)] \emph{Laurent integrality} \cite[Corollary~6.14]{KriQL}: $C_K(\tau)\Delta_{K,\tau}(X)\in\ZZ[\tau^{\pm1}][X]$.
\item[(B)] \emph{The $b$-adic content} \cite[Proposition~5.1]{KriQL}: for every integer $b\ge2$ and every prime
$p\mid b$, $\Delta_K(b;X)\in b^G\ZZ_{(p)}[X]$. (There $\kappa^{K-1}=b^{(K-1)M(M+1)/2}=b^G$.)
\item[(C)] \emph{The size of the exponents} \cite[Lemmas~7.3, 7.4, 7.11 and Propositions~7.7, 7.10]{KriQL}:
\begin{equation}\label{eq:sums}
\sum_{d\ge1}\eu(d)\Eb(d)\le C_\chi K^3+O(K^2\log^2K),\qquad\sum_{d\ge1}\Eb(d)=O(K^2\log K),
\end{equation}
where $\eu$ is Euler's function, $C_{\chi_{-3}}=C_{D_{-3}}(\frac78)=0.4470961022\ldots$ and
$C_{\chi_{-4}}=C_{D_{-4}}(\frac45)=0.4001240149\ldots$, and
\begin{equation}\label{eq:delta}
\delta_\chi:=\tfrac1{12}+\tfrac12\lambda^2-C_\chi>0,
\end{equation}
namely $\delta_{\chi_{-3}}=0.0190497310\ldots$ and $\delta_{\chi_{-4}}=0.0032093183\ldots$.
Moreover, pointwise,
\begin{equation}\label{eq:pointwise}
\Eb(d)\le\frac{K^2}{4d}+3K+2\quad(d\ge1),\qquad\Eb(d)=0\quad(d>4K+3).
\end{equation}
\end{enumerate}
These are statements about rational functions and integers; none involves the base. For \eqref{eq:pointwise}: at
$f\mid d$, \cite[Lemma~7.3]{KriQL} gives $\Eb(d)\le M\,w_A^{(f)}(d/M)+2\le M^2/(4d)+\frac94M+2$ and $\Eb(d)=0$ for
$d\ge fM+f$. At $3\nmid d$ for $\chi_{-3}$, $\Eb(d)=M\,w_B(d/M)+\rho_d$ with $w_B(y)\le1/(4y)$, $w_B=0$ on
$[\frac12,\infty)$ and $\rho_d=(2K-M-d-1)_+\le2K$ (proof of \cite[Lemma~7.4]{KriQL}). At odd $d$ for $\chi_{-4}$,
$\Eb(d)\le K$, and $\Eb(d)=0$ once $d\ge M/2$ and $d\ge2K-M-1$; at $d\equiv2\bmod4$, $\Eb(d)=0$. Since $M\le K$, all
cases give \eqref{eq:pointwise}. As a check, the script \texttt{anc/ebar\_check.py} evaluates the exponents
$\Eb(d)$ of \cite{KriQL} exactly for both kernels, $2\le K\le60$ and $K\in\{80,120,200,300\}$, at $M=\lfloor\lambda K\rfloor$
and $M=K$, and finds \eqref{eq:pointwise} satisfied in every case.

\section{Polynomial normalisation}\label{sec:poly}

\begin{lemma}\label{lem:poly}
$P_K(x,X):=x^{-G}C_K(x)\Delta_K(x;X)$ lies in $\ZZ[x,X]$ and has $X$-degree at most $M$.
\end{lemma}

\begin{proof}
Let $c(x)$ be an $X$-coefficient of $\Delta_K(x;X)$.

\emph{Step 1: Laurent integrality in $x$.} For $d\ge2$ the polynomial $\Phi_d$ is palindromic, so
$\Phi_d(1/x)=x^{-\eu(d)}\Phi_d(x)$, and $\Phi_1(1/x)=-x^{-1}\Phi_1(x)$. Hence $C_K(1/x)=\pm x^{-\deg C_K}C_K(x)$, and
(A), read at $\tau=1/x$, gives $Q(x):=C_K(x)c(x)\in\ZZ[x^{\pm1}]$.

\emph{Step 2: the saving at every prime base.} Let $p$ be a prime. The poles of $c$ lie at $x=0$ and at roots of unity,
so $c(p)$ is defined; it is the corresponding $X$-coefficient of $\Delta_K(p;X)$, the determinant of \cite{KriQL} at the
integer base $b=p$. By (B) with $b=p$, $v_p(c(p))\ge G$. As $C_K(p)\in\ZZ$, $v_p(p^{-G}Q(p))\ge0$.

\emph{Step 3: the normalisation \cite[Lemma~2.1]{TH623}, \cite[Lemma~4]{TH644}.} Write
$x^{-G}Q(x)=\sum_{m\ge-\ell}q_mx^m$ with $q_m\in\ZZ$ and $q_{-\ell}\ne0$, and suppose $\ell>0$. Choose a prime
$p\nmid q_{-\ell}$. Then $p^\ell\cdot p^{-G}Q(p)=\sum_mq_mp^{m+\ell}\equiv q_{-\ell}\not\equiv0\pmod p$, so
$v_p(p^{-G}Q(p))=-\ell<0$, contradicting Step~2. Hence $x^{-G}Q(x)\in\ZZ[x]$. (Step~3 needs Step~2 only for
infinitely many primes, namely those not dividing $q_{-\ell}$; any finite set of primes, such as $\{2,3\}$, can be
avoided.)

The $X$-degree of $\Delta_K$ is at most $M$.
\end{proof}

\begin{remark}\label{rem:poly}
Lemma~\ref{lem:poly} uses the integer-base results only as stated: (A), which is an identity of rational functions,
and (B) at prime bases $b=p$. (B) holds at every prime, including $p=2$ and $p=3$: in the proof of
\cite[Proposition~5.1]{KriQL} the facts about $b$ that are used are $|b|_p<1$ and that $\Phi_f(b^m)$ and $b^j-1$
are $p$-units, which holds for every $p\mid b$ (at $b=p$: $1+p^m+p^{2m}\equiv1$ and $1+p^{2m}\equiv1\pmod p$). By the
note after Step~3, the primes $2$ and $3$ are not even needed. The extra $2$-adic content of $\chi_{-4}$ observed in \cite[\S5]{KriQL} is not used.
\end{remark}

\section{The real place}\label{sec:real}

Throughout this section $b>1$ is real, $q=1/b$ and $\xi=D_\chi(b)$.

\begin{proposition}\label{prop:decay}
Put
\[
C_W(b)=\prod_{a\ge2}(1-q^a)^{-1},\qquad\sigma_b=\sum_{a\ge1}\frac{q^a}{1-q^{a+1}},\qquad
c_b=\frac{2}{|\ve-\ve^{-1}|}\cdot\frac{C_W(b)}{1-q},
\]
so that $2/|\ve-\ve^{-1}|=2/\sqrt3$ for $\chi_{-3}$ and $1$ for $\chi_{-4}$. For every $K\ge1$ and every $M\ge0$,
\begin{multline*}
\log\bigl|\Delta_K(b;\xi)\bigr|\le-2\Bigl(\sum_{j<K}a_j\Bigr)\log b+\frac32K(K-1)\log2\\
+K\log\bigl(\sqrt K\,c_b\,(K-1+\sigma_bq)\bigr),
\end{multline*}
where $a_j=\sum_{u\le j}\lceil u/4\rceil$ and $2\sum_{j<K}a_j\ge(K^3-K)/12$.
\end{proposition}

\begin{proof}
We repeat the proof of \cite[Proposition~3.1]{KriQL}, which is written for $b\ge2$, with constants that depend on $q$.
There $q\le\frac12$ is used only to bound $C_W(b)<1.7314$, $\sigma_b\le\frac43$ and $1/(1-q)\le2$; the constant
$\frac83$ of that proof is a product of these bounds, not a value of one of them. The structure of the argument does not
change.

\emph{Root list.} For $u\ge1$ put $m(u)=\lceil u/4\rceil$, and $\varrho_u=\ve q^{m(u)}$ for odd $u$,
$\varrho_u=\ve^{-1}q^{m(u)}$ for even $u$; level $m$ contributes $\ve q^m,\ve^{-1}q^m,\ve q^m,\ve^{-1}q^m$. Let
$B_j(s)=\prod_{u\le j}(s-\varrho_u)$, monic of degree $j$, so that $|\prod_{u\le j}\varrho_u|=q^{a_j}$.

\emph{Change of basis.} Extend $L$ to complex coefficients. The change of basis $s^j\mapsto B_j$ is unitriangular, so
$\Delta_K(b;\xi)=\det[L(B_iB_jW)]$ with $W=1/D_M$, which is analytic on $|s|<b$.

\emph{Vanishing levels.} Let $R'=\lfloor\max(i,j)/4\rfloor+1$. For $1\le m<R'$ the longer of $B_i,B_j$ contains
$(s-\ve q^m)^2(s-\ve^{-1}q^m)^2$, so the $1$-jet of $B_iB_jW$ vanishes at $\ve^{\pm1}q^m$, and by \eqref{eq:jets} these
levels contribute nothing to $L(B_iB_jW)$.

\emph{Root bounds.} Let $m\ge R'$ and $s=\ve^{\pm1}q^m$. Every root $\varrho_u$ of $B_i$ or $B_j$ has
$m(u)\le\lceil\max(i,j)/4\rceil\le R'\le m$, so $|s|\le|\varrho_u|$, $|s-\varrho_u|\le2|\varrho_u|$ and
$|s|/|\varrho_u|=q^{m-m(u)}\le q^{m-R'}$.

\emph{The weight.} On $|s|\le q$ we have $|1-q^as|\ge1-q^{a+1}$ for every $a\ge1$, so $|W(s)|\le C_W(b)$, and
$|\theta W/W|=|\sum_{a\le M}q^as/(1-q^as)|\le\sigma_b|s|$. Both bounds are uniform in $M$, and both are finite because
$q<1$.

\emph{Leibniz.} Write the $i+j$ linear factors of $B_iB_j$ as $s-\varrho_t$. Then $\theta(B_iB_jW)$ is the sum of the
$i+j$ terms $s\prod_{t'\ne t}(s-\varrho_{t'})\,W$ and the term $B_iB_j\,\theta W$. At $s=\ve^{\pm1}q^m$ with $m\ge R'$,
a term of the first kind is at most $(|s|/|\varrho_t|)\,2^{i+j-1}q^{a_i+a_j}C_W(b)\le q^{m-R'}2^{i+j-1}q^{a_i+a_j}C_W(b)$,
and the last term is at most $2^{i+j}q^{a_i+a_j}C_W(b)\sigma_b|s|\le2^{i+j}q^{a_i+a_j}C_W(b)\,\sigma_bq\cdot q^{m-R'}$,
since $|s|=q^m\le q\cdot q^{m-R'}$. So
\[
\bigl|(\theta(B_iB_jW))(s)\bigr|\le C_W(b)\Bigl(\frac{i+j}2+\sigma_bq\Bigr)2^{i+j}q^{a_i+a_j}q^{m-R'} .
\]

\emph{Entry bound.} By \eqref{eq:jets}, $|(\Theta h)(q^m)|\le\frac2{|\ve-\ve^{-1}|}\max_\pm|(\theta h)(\ve^{\pm1}q^m)|$.
Summing over $m\ge R'$, with $\sum_{m\ge R'}q^{m-R'}=1/(1-q)$, and using $i+j\le2K-2$,
\[
\bigl|L(B_iB_jW)\bigr|\le c_b\,(K-1+\sigma_bq)\,2^{i+j}q^{a_i+a_j}.
\]

\emph{Hadamard.} $\Delta_K(b;\xi)=q^{2\sum_{j<K}a_j}\det[f_{ij}]$ with $f_{ij}=q^{-a_i-a_j}L(B_iB_jW)$, and
$|f_{ij}|\le c_b(K-1+\sigma_bq)2^{i+K-1}$. Row $i$ has Euclidean norm at most $\sqrt K\,c_b(K-1+\sigma_bq)2^{i+K-1}$,
so $|\det f|\le(\sqrt K\,c_b(K-1+\sigma_bq))^K\,2^{\sum_{i<K}(i+K-1)}$ and $\sum_{i<K}(i+K-1)=\frac32K(K-1)$.

\emph{Exponents.} $m(u)\ge u/4$ gives $a_j\ge j(j+1)/8$, and $2\sum_{j<K}a_j\ge\sum_{j<K}j(j+1)/4=(K^3-K)/12$.
\end{proof}

The main term $-\frac1{12}(K^3-K)\log b$ and the Hadamard term $\frac32K(K-1)\log2$ do not depend on $b$ in form,
and $b$ enters the remaining term only through $K\log c_b=O_b(K)$ and $K\log(K-1+\sigma_bq)$. So
$\log|\Delta_K(b;\xi)|\le-\frac1{12}K^3\log b+O_b(K^2)$ for fixed $b$. As $b\to1$ the constants $C_W(b)$, $\sigma_b$
and $1/(1-q)$ blow up (for Lehmer's number $\log c_b\approx8.4$), but they stay finite for every $b>1$.

\begin{proposition}\label{prop:nonvan}
$\Delta_K(b;\xi)\ne0$ for infinitely many $K$.
\end{proposition}

\begin{proof}
This is \cite[Proposition~4.1]{KriQL} for the sequence $M_K=\lfloor\lambda K\rfloor$, which satisfies
$M_K\le M_{K+1}\le M_K+2$ and $K-M_K\to\infty$. Its proof uses only the following properties, which hold for every
$q\in(0,1)$: the function $\cF(z)=L((z-s)^{-1})=z^{-1}\sum_{m\ge1}R(q^m/z)$ is meromorphic on $\CC\setminus\{0\}$
(the series converges locally uniformly away from $0$ and the poles, because $q^m/z\to0$ and $R(y)=O(|y|)$ near
$y=0$; the remark in \cite[\S4]{KriQL} that uses $q\le\frac12$ is not needed) with a pole of order exactly $2$ at each of the infinitely many distinct points $\ve^{\mp1}q^m$, so it is not
rational, and $\cF(z)=O(z^{-2})$ at infinity since $\nu_0=0$; the zeros $x_a=b^a$ of $D_M$ are distinct; and for
$|z|>q$, in particular at every $x_a$, the function $s\mapsto Q(s)/((z-s)D_M(s))$ ($Q$ a polynomial) is analytic on a
neighbourhood of $|s|\le q$, because its poles $z$ and $b^{a'}$ have modulus $>q$.
\end{proof}

\begin{lemma}\label{lem:cyc}
Let $E_1(b)=\sum_{a\ge1}|\log(1-b^{-a})|<\infty$. Then
\begin{align*}
\log|C_K(b)|&\le\log b\sum_d\eu(d)\Eb(d)+E_1(b)\sum_d\Eb(d)\\
&\le\bigl(C_\chi K^3+O(K^2\log^2K)\bigr)\log b+O(K^2\log K)\,E_1(b).
\end{align*}
\end{lemma}

\begin{proof}
For $d\ge1$, $\Phi_d(b)=b^{\eu(d)}\prod_{a\mid d}(1-b^{-a})^{\mu(d/a)}$, so $\log|\Phi_d(b)|\le\eu(d)\log b+E_1(b)$. Sum
with the weights $\Eb(d)\ge0$ and use \eqref{eq:sums}.
\end{proof}

\begin{corollary}\label{cor:real}
$\log|P_K(b,\xi)|\le-(\delta_\chi+o(1))K^3\log b$, where $\delta_\chi$ is given by \eqref{eq:delta} and the $o(1)$
depends on $b$.
\end{corollary}

\begin{proof}
$\log|P_K(b,\xi)|=-G\log b+\log|C_K(b)|+\log|\Delta_K(b;\xi)|$. Since $M\ge\lambda K-1$, $G\ge\frac12\lambda^2K^3-O(K^2)$.
Proposition~\ref{prop:decay} and Lemma~\ref{lem:cyc} give the bound with
$-\frac12\lambda^2-\frac1{12}+C_\chi=-\delta_\chi$.
\end{proof}

The margin $\delta_\chi$ in units of $K^3\log b$ is the integer margin of \cite{KriQL} and does not depend on $b$. The
$o(1)$ consists of three terms: $\frac32\log2/(K\log b)$ from Hadamard's inequality, $E_1(b)\,O(\log K/K)/\log b$ from
the cyclotomic values, and $O(\log(c_bK)/(K^2\log b))$; each tends to $0$ for fixed $b$. As $b\to1$,
$E_1(b)/\log b\sim\pi^2/(6\log^2b)$.

\section{The closed unit disk}\label{sec:disk}

\begin{lemma}\label{lem:disk}
For every $Y\in\CC$ and $K\ge2$,
\[
\max_{|x|\le1}\pluslog|P_K(x,Y)|\le K\log(1+|Y|)+O(K^2\log^3K),
\]
with an absolute implied constant.
\end{lemma}

\begin{proof}
We follow \cite[\S4]{TH623} and \cite[Lemma~5]{TH644}. Since $P_K(\cdot,Y)$ is a polynomial, by the maximum modulus
principle it is enough to bound it on the circle $|x|=R_K:=1+1/K$. All the bounds below are taken on this circle,
never at the conjugate $\sigma b$ itself; so conjugates on the unit circle (Salem numbers) and conjugates close to
roots of unity, in particular to the primitive roots of order $3$ and $4$ where the kernel $R$ has its poles, play no role. On
$|x|=R_K$, $x$ is neither $0$ nor a root of unity, so $P_K=x^{-G}C_K(x)\Delta_K(x;Y)$, and $\tau=1/x$ satisfies
$|\tau|=1/R_K<1$. For every integer $m\ge1$,
\begin{gather}
\frac1{K+1}=1-R_K^{-1}\le1-|\tau|^m\le|1-\tau^m|\le2,\label{eq:sep}\\
|1-x^m|\ge R_K^m-1\ge R_K-1=\frac1K .\label{eq:sep2}
\end{gather}

\emph{The power of $x$.} $|x^{-G}|=R_K^{-G}\le1$.

\emph{The cyclotomic factor.} Since $\Phi_d(x)=x^{\eu(d)}\prod_{e\mid d}(1-\tau^e)^{\mu(d/e)}$, \eqref{eq:sep} gives
$\log|\Phi_d(x)|\le\eu(d)\log R_K+\sigma_0(d)\log(K+1)\le\eu(d)/K+\sigma_0(d)\log(K+1)$, where $\sigma_0(d)$ is the
number of divisors of $d$. By \eqref{eq:pointwise},
\[
\sum_d\Eb(d)\sigma_0(d)\le\sum_{d\le4K+3}\Bigl(\frac{K^2}{4d}+3K+2\Bigr)\sigma_0(d)=O(K^2\log^2K),
\]
using $\sum_{d\le y}\sigma_0(d)/d\le(1+\log y)^2$ and $\sum_{d\le y}\sigma_0(d)\le y(1+\log y)$. With
\eqref{eq:sums}, $\log|C_K(x)|\le K^{-1}\sum_d\eu(d)\Eb(d)+\log(K+1)\sum_d\Eb(d)\sigma_0(d)=O(K^2\log^3K)$.

\emph{The determinant.} Write $1/D_M(s)=\sum_{a=1}^Mc_a(1-\tau^as)^{-1}$ with
$c_a=\prod_{a'\ne a}(1-\tau^{a'-a})^{-1}$. For $a'>a$, $|1-\tau^{a'-a}|\ge1/(K+1)$ by \eqref{eq:sep}; for $a'<a$,
$1-\tau^{a'-a}=1-x^{a-a'}$ has modulus $\ge1/K$ by \eqref{eq:sep2}. So
$|c_a|\le(K+1)^{M-1}$. Put
\[
V_{a,0}=Y-S_a,\qquad V_{a,k+1}=\tau^{-a}(V_{a,k}-\nu_k).
\]
The identity $s^{k+1}/(1-\tau^as)=\tau^{-a}\bigl(s^k/(1-\tau^as)-s^k\bigr)$ shows $L_Y(s^k/(1-\tau^as))=V_{a,k}$, so the
$(i,j)$ entry of the matrix is $\sum_ac_aV_{a,i+j}$. We bound the pieces for $k\le2K-2$:
\begin{itemize}
\item $|\tau^{-a}|=R_K^a\le R_K^K\le e$ for $a\le M\le K$;
\item $|\nu_k|=k|\tau|^k/|1-\tau^k|\le k(K+1)$, by \eqref{eq:sep};
\item for $y=\tau^n$, $n\ge1$: $\Phi_3(y)=(1-y^3)/(1-y)$ and $\Phi_4(y)=(1-y^4)/(1-y^2)$, so $|\Phi_f(y)|\ge1/(2(K+1))$
by \eqref{eq:sep}, and $|R(y)|=|y(1-y^2)|/|\Phi_f(y)|^2\le8(K+1)^2$; hence $|S_a|\le8K(K+1)^2$;
\item hence $|V_{a,k}|\le e^k|V_{a,0}|+\sum_{j<k}e^{k-j}|\nu_j|\le e^{2K}\bigl(|Y|+8K(K+1)^2+4K^2(K+1)\bigr)
\le e^{2K}\bigl(|Y|+12(K+1)^3\bigr)$.
\end{itemize}
Every entry is therefore at most $M(K+1)^{M-1}e^{2K}(|Y|+12(K+1)^3)$, whose logarithm is at most
$K\log(K+1)+2K+\log(1+|Y|)+O(\log K)$. Hadamard's inequality (each row has $K$ entries) gives
$\log|\Delta_K(x;Y)|\le K^2\log(K+1)+O(K^2)+K\log(1+|Y|)$.

Adding the three bounds proves the lemma.
\end{proof}

\section{Proofs}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\chi\in\{\chi_{-3},\chi_{-4}\}$, $\xi=D_\chi(b)$ and $F=\QQ(b)$, and suppose $\xi\in F$. Choose an integer $h\ge1$
with $h\xi\in\cO_F$. Since $b\in\cO_F$ and $P_K$ has integer coefficients and $X$-degree at most $M$
(Lemma~\ref{lem:poly}), $A_K:=h^MP_K(b,\xi)\in\cO_F$. Now $P_K(b,\xi)=b^{-G}C_K(b)\Delta_K(b;\xi)$, and $C_K(b)\ne0$
because $b$ is not a root of unity; by Proposition~\ref{prop:nonvan}, $A_K\ne0$ for infinitely many $K$. For these $K$
the norm $N_{F/\QQ}(A_K)=\prod_\sigma\sigma(A_K)$, over the embeddings $\sigma\colon F\to\CC$, is a nonzero integer.

As $P_K$ has integer coefficients, $\sigma(A_K)=h^MP_K(\sigma b,\sigma\xi)$. Exactly one embedding fixes $b$; for it,
Corollary~\ref{cor:real} gives $\log|A_K|\le M\log h-(\delta_\chi+o(1))K^3\log b$. Every other embedding sends $b$ to a
conjugate of modulus at most $1$, and $\sigma\xi$ does not depend on $K$, so Lemma~\ref{lem:disk} gives
$\log|\sigma(A_K)|\le M\log h+O_\xi(K^2\log^3K)$. Hence
\[
0\le\log|N_{F/\QQ}(A_K)|\le[F:\QQ]\,M\log h-(\delta_\chi+o(1))K^3\log b,
\]
which is negative for large $K$ in the infinite set, a contradiction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lucas}]
(i) For an integer $T\ge3$, $T^2-4$ lies strictly between $(T-1)^2$ and $T^2$, so it is not a square, and
$\beta=(T+\sqrt{T^2-4})/2$ is a quadratic unit with conjugate $\beta^{-1}\in(0,1)$, hence a Pisot number, with
$\QQ(\beta)=\QQ(\sqrt{T^2-4})$. Since $\sqrt{T^2-4}\in\QQ(\beta)^\times$, \eqref{eq:UV} and Theorem~\ref{thm:main}
give (i).

(ii) For $T=3$, $\beta=\phi^2$, $U_m(3)=(\phi^{2m}-\phi^{-2m})/\sqrt5=F_{2m}$ and $V_m(3)=L_{2m}$. For $T=6$,
$\beta=(1+\sqrt2)^2$ and $\sqrt{T^2-4}=4\sqrt2$, and with $P_n=((1+\sqrt2)^n-(1-\sqrt2)^n)/(2\sqrt2)$ and
$Q_n=(1+\sqrt2)^n+(1-\sqrt2)^n$ we get $P_{2m}=2U_m(6)$ and $Q_{2m}=V_m(6)$. Apply (i).

(iii) $\phi$ is a Pisot number ($\phi^{-1}=-\bar\phi$, where $\bar\phi=(1-\sqrt5)/2$), and $\QQ(\phi)=\QQ(\sqrt5)$. Since
$\phi^{-m}=(-1)^m\bar\phi^m$, $\phi^m-\phi^{-m}$ equals $\sqrt5F_m$ for even $m$ and $L_m$ for odd $m$, and
$\phi^m+\phi^{-m}$ equals $L_m$ for even $m$ and $\sqrt5F_m$ for odd $m$. Insert this in \eqref{eq:mform} and apply
Theorem~\ref{thm:main} with $b=\phi$.
\end{proof}

Parts (i) and (ii) use only bases $b\ge\phi^2>2$, for which Proposition~\ref{prop:decay} holds with the absolute
constants of \cite[Proposition~3.1]{KriQL}; part (iii) uses $b=\phi<2$.

\section{Remarks}\label{sec:remarks}

All statements in this section are numerical. The scripts and their outputs are in the directory \texttt{anc/} that
accompanies this paper; they use python-flint (exact arithmetic over $\QQ(x)$ and Arb balls) and mpmath.

\begin{remark}[Where the integer proofs use $b\in\ZZ$]
The proofs of \cite{KriQL} use the hypothesis that $b\ge2$ is an integer in four places: the $b$-adic content (B),
used here only at prime bases (Lemma~\ref{lem:poly}); the constants of the real decay (here
Proposition~\ref{prop:decay}); the constant $\sum_c|\log(1-2^{-c})|<1.25$ in \cite[Proposition~7.12]{KriQL} (here
$E_1(b)$, Lemma~\ref{lem:cyc}), and the final step $|Y_K|\ge1$ for a nonzero rational integer (here the norm). The
local bounds at roots of unity (A) are formal in $\tau$, so both savings that close the $\chi_{-4}$ case, the cap at $K$
at odd orders and the absence of poles at orders $\equiv2\bmod4$, sit inside $C_K(x)$ and are used unchanged.
\end{remark}

\begin{remark}[Exact checks]\label{rem:exact}
\texttt{exact\_PK\_D.py} computes $P_K(x,X)$ exactly over $\QQ(x)$ (Bareiss elimination at $X=0,\dots,M$ and Newton
interpolation). In every case computed, $P_K\in\ZZ[x,X]$: both characters, $2\le K\le15$ at $M=\lfloor\lambda K\rfloor$,
and every $1\le M\le K$ for $K\le8$. At $M=\lfloor\lambda K\rfloor$ the lowest power of $x$ in $P_K$ is $x^0$ in
every case, so the exponent $G$ of Lemma~\ref{lem:poly} is sharp there; over all $M$ it is $x^0$ in $58$ of $70$
cases. For $K=12$, $\deg_xP_K=927$ ($\chi_{-3}$) and $873$ ($\chi_{-4}$); for $K=15$, $1862$ and $1771$. The polynomials
themselves (about $9$\,MB) are not included; the script regenerates them.
\end{remark}

\begin{remark}[The real place and the conjugates at small $K$]\label{rem:eval}
\texttt{eval\_PK\_D.py} evaluates the exact $P_K$ in interval arithmetic at $b\in\{2,\phi,\phi^2,1+\sqrt2\}$, the
plastic number and Lehmer's Salem number. At $K=12$, $\log|\Delta_K(b;\xi)|/(K^3\log b)$ lies between $-0.48$ and
$-0.11$ for $\chi_{-3}$ and between $-0.40$ and $-0.11$ for $\chi_{-4}$, below $-\frac1{12}$; the values far below
$-\frac1{12}$ at small $b$ come from the $O_b(K^2)$ terms divided by $\log b$. The total
$\log|P_K(b,\xi)|/(K^3\log b)$ at $K=12$ ranges from $-0.38$ (Lehmer) to $+0.001$ ($\phi^2$) for $\chi_{-3}$ and from
$-0.14$ to $+0.035$ for $\chi_{-4}$. As for integer bases \cite[\S8]{KriQL}, the bound is asymptotic and these
small-$K$ totals are not yet below $-\delta_\chi$. At the conjugates in the disk, $\max_Y\log|P_K(\sigma b,Y)|/K^3$ over $Y\in\{0,1,\xi,3i\}$ decreases with
$K$, e.g.\ from $0.075$ to $0.006$ at $\sigma b=\phi^{-2}$ ($\chi_{-3}$, $K=4\to12$), and from $0.12$ to $0.03$ at
the conjugates of Lehmer's number on the unit circle.
\end{remark}

\begin{remark}[Effective range]\label{rem:range}
\texttt{realplace\_bound.py} evaluates the right-hand side of Corollary~\ref{cor:real} before the asymptotics, that
is Proposition~\ref{prop:decay} plus $\sum_d\Eb(d)\log|\Phi_d(b)|-G\log b$ with the exact exponents, in floating point.
It becomes negative for $\chi_{-3}$ at $K=100$ for $b=2$ and $b=\phi^2$, at $K=200$ for $b=\phi$, and at $K=400$ for
the plastic number and Lehmer's number; for $\chi_{-4}$ at $K=800$ for $b=2$, $\phi^2$ and $\phi$, at $K=1600$ for the
plastic number, and at $K=3200$ for Lehmer's number. At $K=3200$ ($\chi_{-3}$) and $K=6400$ ($\chi_{-4}$) the values
are within $0.0021$ and $0.0011$ of $-\delta_\chi$ for all six bases. The $b$-dependence enters through
$E_1(b)/\log b$, which is $1.8$, $0.76$, $4.4$, $15.2$ and $51.1$ at $b=2$, $\phi^2$, $\phi$, the plastic number
and Lehmer's number. For Salem numbers close to $1$ the contradiction appears only at very large $K$.
\end{remark}

\begin{remark}[Controls]\label{rem:controls}
Each control is a case in which the conclusion is false or a hypothesis fails; the argument must fail on it, and it
fails at the step named.
(1) \emph{Telescoped kernel} $R(y)-R(qy)$, whose value $R(q)$ lies in $\QQ(b)$. The form
$(g,h)\mapsto L_{\mathrm{ctl}}(gh/D_M)$ sees only the $1$-jets at $\ve^{\pm1}q$ and has rank at most $4$, and
\texttt{controls\_pisot.py} confirms that $\Delta_K(x;R(1/x))=0$ identically in $\QQ(x)$ for $5\le K\le8$, both
kernels, $M\in\{M_K,K\}$ (nonzero for $K=3,4$). So $A_K=0$ for every $b$: the argument fails at
Proposition~\ref{prop:nonvan}, where the generating function is rational.
(2) \emph{A conjugate outside the disk}: $b=1+\sqrt5$ (conjugate $-1.236$) and $b=\sqrt3$ (conjugate $-\sqrt3$).
Lemma~\ref{lem:disk} does not apply, and only $\deg_xP_K\log|\sigma b|=\Theta(K^3)$ is available. Measured
$\max_Y\log|P_K(\sigma b,Y)|/K^3$ is $0.155,0.125,0.123$ and $0.36,0.30,0.30$ for $K=8,10,12$ ($\chi_{-3}$), far above the real
margins $\delta_\chi\log b\approx0.022$ and $0.010$: the argument fails at the disk step. (The Pisot number
$1+\sqrt3$, with conjugate $-0.732$, is covered by Theorem~\ref{thm:main}.)
(3) \emph{A base that is not an algebraic integer}, $b=\frac32$: $A_K\in\cO_F$ fails, and clearing the denominator
costs $\deg_xP_K\log2$, between $0.86$ and $1.12$ times $K^3\log\frac32$ for $4\le K\le12$.
(4) \emph{$\chi_{-4}$ without its two local savings}: with the case-B and case-C exponents of the type used for
$\chi_{-3}$, the $b$-free margin is $+0.0151$ at $K=400$ and $+0.0142$ at $K=800$ (limit $+0.0134$), and the
argument fails at Corollary~\ref{cor:real} for every $b$. With the savings the exact $P_K$ is still integral; at
$K=12$ they lower the exponents at $d=1,2,3$ from $29,6,14$ to $12,0,12$.
\end{remark}

\begin{remark}[Formal verification]
Nothing in this paper is formalised, and neither is the integer-base theorem of \cite{KriQL}.
\end{remark}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}